\documentclass[11pt]{article}
\usepackage[margin=1in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Geometric Frustration in Two-Dimensional Tensor Price Geometry},pdfauthor={Esther Notik}}
\definecolor{sea}{RGB}{0,94,94}
\definecolor{rust}{RGB}{163,62,21}
\newtheorem{lemma}{Lemma}
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\newtheorem{aux}{Lemma}

\newcommand{\R}{\mathbb R}

\newcommand{\p}{\varphi}
\newcommand{\al}{\alpha}
\newcommand{\be}{\beta}

\newcommand{\ang}{^{\circ}}
\newcommand{\co}{c_0}

\newcommand{\arsinh}{\operatorname{arsinh}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\dd}{\mathrm d}
\newcommand{\half}{\tfrac12}
\allowdisplaybreaks
\title{\bfseries Geometric Frustration in Two-Dimensional\\ Tensor Price Geometry}
\author{Esther Notik}
\date{17 December 2026}
\begin{document}
\maketitle

\begin{abstract}
On four planar sites we compare six independent binary wires, one per pair, with three bits shared by all four sites. Their price difference is the measure of lines separating two sites from the other two. If all distinct sites are at distance at least $s>0$, the minimum is $(3-3\sqrt3/2)s$, attained only by an equilateral triangle with its center. For two cells sharing three sites, the least possible maximum and sum of the excesses above this minimum are $0.0589053404\ldots\,s$ and $0.0818579773\ldots\,s$, respectively. We classify both optimal pairs. Relative to a shared center, the two private sites are $60^\circ$ apart at radius $s$ in the first pair and lie on one ray at radii $s$ and $2s$ in the second. The second constant also gives a sharp bound for finite families in terms of the vertex-cover number of the overlap graph. We derive the one-cell hyperbolic bound, recover Gaussian curvature from a local minimum and realize the gap as a difference of losses under reduction at a prime. For every placement of four distinct planar sites, the direct sum of the two tensors has strictly larger integrated log rank than Euclidean spectral price.
\end{abstract}

\section{A local minimum that cannot be shared}

A \emph{cell} is a set $Q$ of four distinct sites. For any nonempty finite set $I$ let $W(I)$ be half the perimeter of its convex hull, counting a segment twice in the perimeter and assigning zero to a singleton. Define
\begin{equation}\label{eq:F}
 F(Q)=\sum_{\{i,j\}\subset Q}d(i,j)-3W(Q).
\end{equation}
In the plane, $F$ is the total mass of three classes of separating lines. Each class can be eliminated separately by making the two segments of a prescribed pairing intersect. All three preferences cannot be satisfied together. A second obstruction appears when we try to place two cells so that both attain their isolated minimum.

We assume throughout that \emph{all distinct sites in the entire family} are at distance at least $s>0$, including sites that occur in different cells only. This fixes the scale and keeps private sites distinct. For Euclidean cells write
\[
 \co=3-\frac{3\sqrt3}{2},\qquad E(Q)=F(Q)-\co s .
\]
Two distinct cells are neighbors if they share three sites. Each then has one \emph{private site}, the site absent from the other cell. The overlap graph has the cells as vertices and these pairs as edges. A vertex cover is a set of vertices meeting every edge. Denote its minimum cardinality by $\tau$.

\paragraph{Why four sites?}
If $S$ can be obtained from $T$ by local linear maps, every spectral point $f$ satisfies $f(S)\le f(T)$ \cite{strassen}. Thus a single strict inequality $f(S)>f(T)$ rules out this restriction. In the Euclidean spectral system of \cite{oai}, a binary wire costs the distance between its endpoints, and a bit shared by planar sites costs half the perimeter of their convex hull. For products of independent shared labels these prices agree with the Crofton integral of the base-two logarithm of the flattening rank. Proposition~\ref{prop:directsum} shows how this agreement fails on a direct sum.

With at most three sites, each nontrivial bipartition isolates a single site. Four sites allow two tensors to have identical singleton ranks and different ranks on a balanced cut. Let $U_Q$ share one binary wire between every pair and let $V_Q$ share three common bits among all four sites. Each has local dimension eight and singleton ranks eight. Their balanced ranks are $16$ and $8$, respectively. Thus flattening ranks alone rule out obtaining $U_Q$ from $V_Q$. Our question is quantitative. How small can their price difference $F(Q)$ be as we vary the placement?

Without a lower bound on distances, the gap can be arbitrarily small even relative to the perimeter, as sites coalesce in the extremal polygons of \cite{lp}. Separation gives a positive minimum. Requiring neighboring cells to share three sites then prevents them from both attaining this minimum.

\paragraph{Results.}
Theorem~\ref{thm:single} gives the sharp one-cell bounds, including the unattained infimum $(2-\sqrt2)s$ in strictly convex Euclidean position. Our main result, Theorem~\ref{thm:overlap}, identifies different optimal pairs for the maximum and the sum of the excesses. The minimum sum at unit separation is the sharp coefficient in the family bound
\[
 \sum_Q E(Q)\ \ge\ \beta s\,\tau,\qquad \beta=0.0818579773\ldots .
\]
We use the geometry of near-minimizers to pass from pair inequalities to integral vertex covers.

On a smooth Hadamard surface, Theorem~\ref{thm:local} recovers the Gaussian curvature at a point from the small-radius expansion of the least gap in a ball about that point. Proposition~\ref{prop:prime} realizes the gap as the difference between the losses of integrated log rank of two equal-height integral tensors under reduction at a chosen prime.

\paragraph{Relation to prior work.}
Geometric frustration describes incompatibility among preferred local arrangements \cite{grason,ronceray}. Graph formulations include the incompatible flows of Ortiz-Tav\'arez et al.\ \cite{ortiz}. Here the objective is a specified tensor-price difference. No physical interaction law is assumed.

For convex Euclidean quadrilaterals, $F$ is exactly the slack in the four-vertex case of the polygon inequality of Larcher and Pillichshammer \cite[Theorem 2]{lp}, also discussed by Dumitrescu \cite{dumi}. For $n$ vertices of a convex polygon the sum of pair distances is at least $(n-1)/2$ times the perimeter, strictly for $n\ge4$. Thus $F>0$ in convex position. Our additive remainder uses a lower bound on every pair distance. We also allow one site inside the triangle of the other three. The two cells are coupled by separation of the private sites.

Section~9 of our earlier note \cite{notik} gives the tour-crossing argument used in Lemma~\ref{lem:split} and identifies the kernel of the map from the seven cut weights to the six pair distances. The formula for the measure of planar lines separating two disjoint compact convex sets is classical \cite[Chapter~3, Section~3, pp.~32--34]{santalo}. Koebis and Grenfell \cite{koebis} maximize a normalized sum of pairwise distances subject to bounds on tour length and the number of sites in a metric space. Here we minimize a difference under a separation constraint. Heddon \cite{heddon} studies direct-sum defects of the planar cut-rank integral on the unit square.

\section{Tensor costs and separating lines}\label{sec:cuts}
\subsection{Two tensors with the same local dimensions}
For sites $I$, let $\Delta_I(q)=\sum_{a=1}^q\bigotimes_{i\in I} e_a^{(i)}$, padded by trivial factors elsewhere. Products group all factors at each site. Use the cost rule
\[
 C\left(\bigotimes_j\Delta_{I_j}(q_j)\right)
   =\sum_j W(I_j)\log_2 q_j .
\]
On $Q$ compare the complete-graph tensor with three common bits,
\[
 U_Q=\bigotimes_{\{i,j\}\subset Q}\Delta_{\{i,j\}}(2),\qquad
 V_Q=\Delta_Q(2)^{\otimes3}\simeq\Delta_Q(8).
\]
Each tensor has local dimension eight at every site. Each wire has cost $d(i,j)$, giving $C(U_Q)-C(V_Q)=F(Q)$. The underlying graph and shared-label tensors are standard \cite{cvz,vc}. For example, the edge-connectivity theorem of Vrana and Christandl \cite[Theorem 1]{vc} explains the role of three common bits for the complete graph on four vertices. Our gap also depends on placement.

For a nonzero tensor $T$, write $\rk_L(T)$ for the matrix rank across the bipartition induced by a line $L$. Use invariant line measure $\mu$ normalized so that the lines meeting a segment have mass equal to its length. The integrated log rank is
\[
 C(T)=\int \log_2\rk_L(T)\,\dd\mu(L).
\]
Trivial cuts contribute zero. A common label has rank $q$ on cuts splitting its sites and rank one otherwise. Ranks multiply on products. The mass of lines splitting a set $I$ equals $W(I)$ by the boundary count in Lemma~\ref{lem:split}, so the integral gives the cost rule above. The cut ranks of $U_Q,V_Q$ are $8,8$ for singleton splits and $16,8$ for balanced splits. Thus only balanced splits contribute to the gap, each with coefficient one.

In the Euclidean plane the same costs on these products follow from the compatible spectral system of \cite[Theorems~1.1 and~5.3]{oai}. For related treatments see \cite{zhou,tomar}. The geometric proofs below are independent of the existence of spectral systems.

\subsection{Three competing splits}
Use $AB$ for $d(A,B)$ in expressions for lengths. Write $W(ABC)$ for $W(\{A,B,C\})$, and similarly for larger sets. For $Q=\{A,B,C,D\}$ put
\[
 \Phi_{AC\mid BD}=W(ABC)+W(ACD)-AC-W(Q)
   =\tfrac12(AB+BC+CD+DA)-W(Q).
\]
The equality uses the triangle half-perimeter formula, valid also on collinear triples. The second formula shows that exchanging the two pairs has no effect.

\begin{lemma}[Split identity]\label{lem:split}
In the Euclidean or hyperbolic plane, $\Phi_{AC\mid BD}$ equals the mass of geodesic lines strictly separating the closed segments $AC$ and $BD$. It vanishes precisely when these segments intersect. Moreover
\[
 F(Q)=\Phi_{AC\mid BD}+\Phi_{AB\mid CD}+\Phi_{AD\mid BC}.
\]
\end{lemma}
\begin{proof}
For uniform Euclidean unit normals multiply Lebesgue measure on thresholds by $\pi/2$, since the mean absolute cosine is $2/\pi$ \cite{santalo}. In the hyperbolic plane use invariant Crofton measure normalized to length \cite{robertson}. Lines through a fixed site have measure zero. Almost every line splitting the sites intersects the hull boundary twice, so its total splitting mass is $W$. For a segment this is the normalization itself.

A splitting line crosses the cyclic tour $ABCDA$ twice except for the alternating split $AC\mid BD$, when it crosses four times. Integration proves the first formula. Disjoint compact segments admit an open set of strict separators, of positive measure. In the Klein disk one uses the same separation argument for straight chords. Intersecting segments have no strict separator. Finally, each of the six edges appears twice among the three tours.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.02,thick]
\foreach \i in {0,1,2}{
\begin{scope}[xshift=\i*4.6cm]
\coordinate (A) at (-1.28,.65);\coordinate (B) at (1.28,.65);
\coordinate (C) at (1.28,-.65);\coordinate (D) at (-1.28,-.65);
\draw[gray!38] (A)--(B)--(C)--(D)--cycle;
\ifnum\i=0
 \draw[sea,very thick] (A)--(C);\draw[rust,very thick] (B)--(D);
 \node at (0,-1.37) {\small $AC\mid BD$};
\fi
\ifnum\i=1
 \draw[sea,very thick] (A)--(B);\draw[rust,very thick] (C)--(D);
 \draw[densely dashed] (-1.53,0)--(1.53,0);
 \node at (0,-1.37) {\small $AB\mid CD$};
\fi
\ifnum\i=2
 \draw[sea,very thick] (A)--(D);\draw[rust,very thick] (B)--(C);
 \draw[densely dashed] (0,-.84)--(0,.84);
 \node at (0,-1.37) {\small $AD\mid BC$};
\fi
\foreach \v/\o in {A/above,B/above,C/below,D/below}
 \fill (\v) circle (1.6pt) node[\o]{\small $\v$};
\end{scope}}
\end{tikzpicture}
\caption{The three splits of a rectangle. The diagonals meet, so the first mass vanishes. Each dashed line is one separator for a split of positive mass.}
\label{fig:cuts}
\end{figure}

These computations use a cut diversity in the sense of Bryant and Tupper \cite{bt}. In convex order the two positive masses are half the differences between the diagonal sum and the respective opposite-side sums, as in circular split geometry \cite{terhorst}. In Berger's universal vector space $\operatorname{Aff}(E,\R)^*$ a site is its evaluation functional $j(x)$, with $j(x)(1)=1$ \cite{berger}. A projective covector determines the signs of the sites up to simultaneous reversal. Each split therefore selects a region of the dual projective plane. The choice of geometry fixes its mass.

\clearpage
\section{The sharp one-cell bounds}\label{sec:single}
Let $M_\kappa$ be the complete simply connected plane of curvature $-\kappa^2$, where $\kappa\ge0$. At equal radius $r$ on two rays making angle $\theta\in[0,\pi]$, the opposite side has length $2b_\kappa(r,\theta)$ with
\[
 b_0(r,\theta)=r\sin(\theta/2),\qquad
 b_\kappa(r,\theta)=\kappa^{-1}\arsinh\!\left(\sinh(\kappa r)\sin(\theta/2)\right)
 \quad(\kappa>0).
\]
Write $h_\kappa=r-b_\kappa$ and set
\[
 A_\kappa(s)=3h_\kappa(s,2\pi/3),\qquad B_\kappa(s)=2h_\kappa(s,\pi/2).
\]

\begin{lemma}[Hinge estimates]\label{lem:hinge}
For fixed $r>0$, $h_\kappa$ is strictly convex in the angle. At fixed angle it is nondecreasing and concave in $r$, vanishes at zero and increases strictly unless $\theta=\pi$. In particular $0<A_\kappa(s)<B_\kappa(s)$.
\end{lemma}
\begin{proof}
The sine of the half-angle is strictly concave, and $\arsinh$ is increasing and concave on nonnegative arguments. Put $c=\sin(\theta/2)$ and $u=\kappa r$. The radial derivative of $b_\kappa$ is $c\cosh u/\sqrt{1+c^2\sinh^2u}$. Its square lies in $[0,1]$ and is nondecreasing. This also covers $\kappa=0$. Use strict convexity at $2\pi/3=(2/3)(\pi/2)+(1/3)\pi$ and $h_\kappa(s,\pi)=0$.
\end{proof}

\begin{theorem}[One cell]\label{thm:single}
An $s$-separated four-site set in $M_\kappa$ satisfies $F\ge A_\kappa(s)$. Equality holds precisely for a center and three points at radius $s$ on rays spaced by $120\ang$. In strictly convex position $F>B_\kappa(s)$ and $B_\kappa(s)$ is the infimum. In particular
\[
 A_0(s)=(3-3\sqrt3/2)s,\qquad B_0(s)=(2-\sqrt2)s .
\]
\end{theorem}
\begin{proof}
Write $d_\kappa(a,b,\theta)$ for the opposite side of a hinge of lengths $a,b$ and included angle $\theta$. Put
\[
 g_\kappa(a,b,\theta)=\half(a+b-d_\kappa(a,b,\theta)).
\]
By the triangle inequality, increasing a radius by $t$ increases the chord by at most $t$. Thus $g_\kappa$ is nondecreasing in both radii, strictly so at positive radii and angles in $(0,\pi)$. At equal radii $g_\kappa=h_\kappa$.

\emph{One site in the closed triangle of the other three.}
From this site $P$, order the outer points cyclically with radii $r_i$ and angular gaps $\theta_i$. Each gap is at most $\pi$, since otherwise all three rays lie in an open half-plane. For collinear sites use a middle point and gaps $0,\pi,\pi$. The sum of the outer distances equals $2W(Q)$, including a degenerate triangle. Consequently $F=\sum_i r_i-W(Q)$, and cyclic summation gives
\begin{equation}\label{eq:cyclic}
 F=\sum_i g_\kappa(r_i,r_{i+1},\theta_i)
 \ge\sum_i h_\kappa(s,\theta_i)\ge 3h_\kappa(s,2\pi/3).
\end{equation}
Equality forces equal gaps and then all radii $s$. Conversely the three outer distances in this configuration are at least $\sqrt3 s$, since $\arsinh(c\sinh u)\ge cu$ by concavity for $0\le c\le1$.

\emph{Four extreme sites.}
Take $P$ at the intersection of the diagonals. The four gaps alternate between $\theta$ and $\pi-\theta$. The diagonal sum is the sum of the radii, so again the first identity in \eqref{eq:cyclic} holds with four terms. Let $a$ be the smallest radius. Each of the other three is at least $b=\max(a,s-a)$ by separation through $P$. The two hinges incident to $a$ admit the common lower radius $a$, and the other two admit $b$. Thus
\[
 F\ge2h_\kappa(a,\pi/2)+2h_\kappa(b,\pi/2)
 \ge2h_\kappa(a+b,\pi/2)\ge B_\kappa(s).
\]
The first step uses angle convexity, the second radial concavity and vanishing at zero. Equality would force right angles, all radii equal by strict hinge monotonicity, and $a=b=s/2$. Adjacent sites would be closer than $s$.

For sharpness put opposite points at radii $\varepsilon,s$ on one axis through $P$, and the other pair at radii $s,s$ on the perpendicular axis. For $0<\varepsilon<s$ the right-triangle formula gives separation. As $\varepsilon\downarrow0$ the two incident hinges tend to zero. The others contribute $B_\kappa(s)$ in total.
\end{proof}

\begin{corollary}[Largest split]\label{cor:largest}
The smallest possible value of $\max\Phi$ over the three splits is $A_\kappa(s)/3$. In strictly convex position its infimum is $B_\kappa(s)/2$.
\end{corollary}
\begin{proof}
Use Lemma~\ref{lem:split} and rotational symmetry at the centered optimizer. In convex position one split vanishes, and reflection exchanges the remaining splits in the limiting family above.
\end{proof}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[scale=1.14,thick]
\begin{scope}
\draw[gray!50,dashed] (0,0) circle(1.05);
\draw[sea,fill=sea!4] (90:1.05)--(210:1.05)--(330:1.05)--cycle;
\foreach \a in {90,210,330}{\draw (0,0)--(\a:1.05);\fill (\a:1.05) circle(1.6pt);}
\fill[rust] (0,0) circle(2pt);
\node at (0,-1.48){\small $3-3\sqrt3/2$};
\end{scope}
\begin{scope}[xshift=4cm]
\draw[sea,fill=sea!4] (0,.2)--(-1,0)--(0,-1)--(1,0)--cycle;
\draw (-1,0)--(1,0) (0,.2)--(0,-1);
\foreach \x/\y in {-1/0,1/0,0/-1}{\fill (\x,\y) circle(1.6pt);}
\fill[rust] (0,.2) circle(2pt);
\draw[rust,->] (0,.97)--(0,.34);
\node at (0,-1.48){\small $\longrightarrow 2-\sqrt2$};
\end{scope}
\begin{scope}[xshift=8cm]
\draw[sea,fill=sea!4] (-.78,-.78) rectangle (.78,.78);
\draw (-.78,-.78)--(.78,.78) (-.78,.78)--(.78,-.78);
\foreach \x in {-.78,.78}{\foreach \y in {-.78,.78}{\fill (\x,\y) circle(1.6pt);}}
\node at (0,-1.48){\small $2(\sqrt2-1)$};
\end{scope}
\end{tikzpicture}
\caption{Euclidean values of $F/s$, drawn at different scales. The center of the left triangle is a site. The other diagonal intersections are auxiliary points. The middle configuration approaches the convex infimum.}
\end{figure}

For $\kappa>0$, radial concavity makes $A_\kappa(s)/s=3h_1(\kappa s,2\pi/3)/(\kappa s)$ nonincreasing in $\kappa s$. At fixed $\kappa>0$, $\arsinh(c\sinh u)=u+\log c+o(1)$ for fixed $c>0$ as $u\to\infty$, so $A_\kappa(s)\to(3/\kappa)\log(2/\sqrt3)$, with natural logarithms.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.59cm,y=4.20cm]
\foreach \y in {0.2,0.4,0.6}{
  \draw[gray!30] (0,\y)--(6,\y);
  \node[left] at (0,\y) {\footnotesize $\y$};}
\draw[->] (0,0)--(6.45,0) node[right] {\small $\kappa s$};
\draw[->] (0,0)--(0,.71);
\foreach \x in {0,1,...,6}{
  \draw (\x,0)--(\x,-.013) node[below] {\footnotesize $\x$};}
\draw[sea,very thick] plot[smooth] coordinates {(0.000,0.4019238) (0.125,0.4002399) (0.250,0.3952777) (0.375,0.3872952) (0.500,0.3766904) (0.625,0.3639584) (0.750,0.3496419) (0.875,0.3342832) (1.000,0.3183838) (1.125,0.3023761) (1.250,0.2866089) (1.375,0.2713451) (1.500,0.2567673) (1.625,0.2429895) (1.750,0.2300705) (1.875,0.2180274) (2.000,0.2068473) (2.125,0.1964972) (2.250,0.1869314) (2.375,0.1780977) (2.500,0.1699410) (2.625,0.1624063) (2.750,0.1554404) (2.875,0.1489932) (3.000,0.1430178) (3.125,0.1374714) (3.250,0.1323148) (3.375,0.1275124) (3.500,0.1230321) (3.625,0.1188452) (3.750,0.1149255) (3.875,0.1112497) (4.000,0.1077970) (4.125,0.1045484) (4.250,0.1014870) (4.375,0.0985976) (4.500,0.0958666) (4.625,0.0932815) (4.750,0.0908312) (4.875,0.0885056) (5.000,0.0862955) (5.125,0.0841927) (5.250,0.0821896) (5.375,0.0802794) (5.500,0.0784557) (5.625,0.0767129) (5.750,0.0750457) (5.875,0.0734494) (6.000,0.0719195)};
\draw[rust,very thick,dashed] plot[smooth] coordinates {(0.000,0.5857864) (0.125,0.5839500) (0.250,0.5785009) (0.375,0.5696166) (0.500,0.5575846) (0.625,0.5427885) (0.750,0.5256878) (0.875,0.5067912) (1.000,0.4866260) (1.125,0.4657065) (1.250,0.4445058) (1.375,0.4234339) (1.500,0.4028253) (1.625,0.3829353) (1.750,0.3639431) (1.875,0.3459617) (2.000,0.3290488) (2.125,0.3132189) (2.250,0.2984553) (2.375,0.2847190) (2.500,0.2719573) (2.625,0.2601095) (2.750,0.2491113) (2.875,0.2388980) (3.000,0.2294067) (3.125,0.2205775) (3.250,0.2123543) (3.375,0.2046851) (3.500,0.1975222) (3.625,0.1908219) (3.750,0.1845447) (3.875,0.1786546) (4.000,0.1731192) (4.125,0.1679091) (4.250,0.1629978) (4.375,0.1583612) (4.500,0.1539779) (4.625,0.1498281) (4.750,0.1458942) (4.875,0.1421601) (5.000,0.1386113) (5.125,0.1352344) (5.250,0.1320175) (5.375,0.1289496) (5.500,0.1260207) (5.625,0.1232215) (5.750,0.1205438) (5.875,0.1179798) (6.000,0.1155225)};
\draw[sea,very thick] (3.15,.55)--(3.72,.55) node[right,black] {\small $A_\kappa(s)/s$};
\draw[rust,very thick,dashed] (3.15,.42)--(3.72,.42) node[right,black] {\small $B_\kappa(s)/s$};
\end{tikzpicture}
\caption{The two sharp costs divided by the separation. The values at zero give the Euclidean limits. Both normalized costs decrease as the dimensionless product $\kappa s$ increases.}
\end{figure}
\clearpage
\section{Overlapping cells and the two optimal pairs}\label{sec:main}
Return to the Euclidean plane. All cells in the family are distinct four-element subsets of the same $s$-separated collection of sites. An isometry and a common change of scale preserve the equality questions. We give coordinates at $s=1$ and multiply them by $s$ in general.

\begin{theorem}[Sharp overlap inequalities]\label{thm:overlap}
Every neighboring pair $Q,R$ satisfies
\begin{align}
 \max\{E(Q),E(R)\}&\ge \al s, &\al&=0.0589053404\ldots,\label{eq:max}\\
 E(Q)+E(R)&\ge \be s, &\be&=0.0818579773\ldots .\label{eq:sum}
\end{align}
For each inequality the equality configuration is unique up to isometry, exchange of cells and relabeling. The constants and configurations are given exactly below. For every finite family of $N$ cells,
\begin{equation}\label{eq:family}
 \sum_Q F(Q)\ \ge\ N\co s+\be s\,\tau .
\end{equation}
Equality holds precisely when the overlap graph consists of isolated vertices with $E=0$ and disjoint isolated edges attaining \eqref{eq:sum}. The coefficient $\be$ is optimal.
\end{theorem}

Write the two cells as $PABX$ and $PABY$. In both equality configurations the three shared sites can be written as
\begin{equation}\label{eq:shared}
 P=(0,0),\qquad A=(-\cos a,\sin a),\qquad B=(-\cos a,-\sin a).
\end{equation}
\paragraph{The minimax pair.} Set $w=\cos(\pi/12)$ and
\[
 u=\frac{\sqrt{w^2+8}-w}{4},\qquad a_*=2\arcsin u,\qquad
 \al=3-\sin a_*-2w\cos(a_*/2)-\co .
\]
Take $a=a_*=60.75860976\ldots\ang$ and
\[
 X=(\sqrt3/2,1/2),\qquad Y=(\sqrt3/2,-1/2).
\]
Both excesses equal $\al$ at unit separation. The shared angle $APB$ is approximately $121.5172\ang$, slightly larger than its value in the isolated minimizer.

\paragraph{The minimum-sum pair.} Let $x_*$ be the unique root in $(0,1)$ of
\[
 \frac{2x}{\sqrt{1-x^2}}=\frac1{\sqrt{2+2x}}+\frac2{\sqrt{5+4x}} .
\]
Put $a=\arccos x_*=56.70098981\ldots\ang$ and $X=(1,0)$, $Y=(2,0)$. Then
\[
 \be=7-2\sqrt{1-x_*^2}-\sqrt{2+2x_*}-\sqrt{5+4x_*}-2\co .
\]
The individual excesses are $0.0021409723\ldots$ and $0.0797170050\ldots$. The root is unique since the left side increases from zero to infinity and the right side decreases. Substitution at $0.54900837884$ and $0.54900837885$ brackets it. In particular $0<\al<\be<0.082$. In either example $XY=1$, $AB=2\sin a>1$, and all four angles from a shared outer ray to a private ray exceed $60\ang$. With every radius at least one, this verifies all separation inequalities. Substituting the radii and chords in \eqref{eq:cyclic} gives the indicated costs.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[scale=1.50,thick]
\foreach \u/\g/\a in {0/60.75861/30,5.2/56.70099/0}{
\begin{scope}[xshift=\u cm]
\coordinate (P) at (0,0);
\coordinate (A) at (180-\g:1); \coordinate (B) at (180+\g:1);
\coordinate (X) at (\a:1);
\ifnum\a=0 \coordinate (Y) at (2,0); \else \coordinate (Y) at (-\a:1); \fi
\draw[gray!50,densely dotted] (P) circle(1);
\draw[sea] (X)--(A)--(B)--(X);
\draw[rust,dashed] (A)--(Y)--(B);
\draw[black!70] (A)--(P)--(B) (P)--(X) (P)--(Y);
\draw[rust] (X)--(Y);
\foreach \v/\w in {P/left,A/above,B/below}
\fill (\v) circle (1.5pt) node[\w] {\small $\v$};
\fill[sea] (X) circle (1.7pt);
\ifnum\a=0 \node[sea,fill=white,inner sep=.6pt] at (1.24,.13) {\small $X$};
\else \node[sea,above right] at (X) {\small $X$};\fi
\fill[rust] (Y) circle (1.7pt) node[below right] {\small $Y$};
\end{scope}}
\node[sea] at (0,-1.68) {\small\bfseries Minimum of the maximum};
\node[sea] at (5.65,-1.68) {\small\bfseries Minimum of the sum};
\end{tikzpicture}
\caption{The two equality configurations of Theorem~\ref{thm:overlap}. Solid and dashed edges distinguish the outer triangles. Left, the private sites $X,Y$ are $60\ang$ apart on the unit circle. Right, their radii are one and two. The segment $XY$ has the minimum allowed length in both cases.}
\label{fig:pair}
\end{figure}

\paragraph{Proof strategy.}
In Sections~\ref{sec:rigidity}--\ref{sec:family} normalize $s=1$ and call a cell \emph{low} if $E\le\be$. A pair containing a cell above this threshold satisfies both pair bounds strictly. We first show that low neighbors have a common interior site. A bound on the region available to each private site gives \eqref{eq:max}. Concavity in the private radii gives \eqref{eq:sum}. To prove \eqref{eq:family} we first remove cliques forced by long radii, then use a coloring to bound the vertex-cover number of the remaining graph.

\section{A common center for low neighbors}\label{sec:rigidity}
In the Euclidean case $g_0(a,b,t)$ is jointly concave in the radii since the opposite side is a norm of a linear map. With one radius fixed and positive, the chord is strictly convex in the other when $0<t<\pi$. We will repeatedly decrease radii to bound the objective from below. The comparison configuration need not remain separated. We impose separation on the original sites whenever we relate two radii or angles.

By Theorem~\ref{thm:single}, a low cell has one site in the closed triangle of the other three. Fix an angular gap $t$ at that site. Shrink to unit radii and average the remaining two gaps in \eqref{eq:cyclic}. This gives
\[
 0.484>F\ge 3-\sin(t/2)-2\cos(t/4),\qquad 78\ang<t<161\ang .
\]
Indeed the lower bound decreases up to $120\ang$ and then increases, and exceeds $0.484$ at both endpoints. Thus the site is strictly interior and unique. We call it the center.

\paragraph{One free radius.} Shrink two radii to one. Orient the two rays as in \eqref{eq:shared} with half-angle $a$ and write the third site as $(r\cos\p,r\sin\p)$, $|\p|\le a$. The bound on $|\p|$ follows because no gap exceeds $\pi$. After shrinking, the cost is
\[
 H(r,a,\p)=2+r-\sin a-\frac{D_++D_-}2,\quad
 D_\pm^2=1+r^2+2r\cos(a\pm\p).
\]
The half-sum of distances increases strictly with $\cos\p$ for $0<a<\pi/2$ and $|\p|\le a$. Indeed its square is $(M+\sqrt{M^2-4r^2\sin^2 a\sin^2\p})/2$ with $M=1+r^2+2r\cos a\cos\p$. Consequently $H(r,a,\p)\ge H(r,a,0)$. For $L>0$, tangency of the square root and Cauchy--Schwarz give
\[
 H(r,a,0)\ge 2+r-\frac L2-\frac{1+r^2}{2L}-\sqrt{1+(r/L)^2}.
\]
If the sum of the three radii were at least $4.1$, shrink to that sum with all radii at least one. Concavity of the hinge sum bounds it below by the least value at a permutation of $(2.1,1,1)$. The last display at $L=2.81$ exceeds $\co+0.082$. Thus the radial sum is less than $4.1$, and every radius is less than $2.1$.

\subsection{A bound from two specified radii}
The next calculation will exclude different centers and long shared radii. For three radii with lower bounds $a,b,1$, put $x$ equal to the cosine between the first two. Shrink to these lower bounds, use $2t\le L+t^2/L$ on the three chords with parameters $L,M,N$ in order $ab,a1,b1$, and maximize over the last unit direction. Its contribution involves the norm of the sum of the first two vectors divided respectively by $M,N$. Applying the same inequality to this norm with parameter $d$ gives $F\ge B(x)$, where
\[
\begin{aligned}
 4B(x)={}&4(a+b+1)-L-M-N-\frac{a^2+b^2-2abx}{L}\\
         &-\frac{a^2+1}{M}-\frac{b^2+1}{N}-d
         -\frac{(a/M)^2+(b/N)^2+2abx/(MN)}d .
\end{aligned}
\]
The following decimals are exact rationals. On each indicated interval the affine function $B$ exceeds $0.485$. This is checked at the specified endpoint by the slope, or everywhere when $d=L/(MN)$, denoted by a star.
\[
\begin{array}{cc|cccc|c}
 a&b&L&M&N&d&\text{excluded range}\\\hline
 1.45&1&1.865&2.274&1.790&.791&x\ge-.13\\
 1.45&1&2.366&2.051&1.513&.365&x\le-.86\\
 1.45&1.13&2.081&2.225&1.877&.748&x\ge-.29\\
 1.45&1.13&2.450&2.055&1.682&.437&x\le-.80\\
 1.45&1.27&2.436&2.116&1.915& * &\text{all}\\
 1.50&1.25&2.466&2.169&1.890& * &\text{all}
\end{array}
\]

\begin{aux}[Common center]\label{lem:center}Low neighbors have the same center. Their two shared outer radii are less than $1.45$.\end{aux}
\begin{proof}
If both centers were private, write $Z_i$ for the shared outer sites and $P$ for either center. With $R=\sum r_i$, Cauchy--Schwarz gives
\[
 |\textstyle\sum Z_i-3P|^2
 =3\sum r_i^2-\sum_{i<j}|Z_i-Z_j|^2
 \le 3((R-2)^2+2)-\tfrac43(R-.484)^2<2 .
\]
For the last step check both endpoints of $[3,4.1]$ by convexity. The two centers would be at distance at most $2\sqrt2/3<1$.

If exactly one center is private, the shared triangle is its outer triangle. The two edges incident to the other center have lengths above $2\sin39\ang>1.25$, and one exceeds $2\sin(199\ang/4)>1.50$ since their gaps total more than $199\ang$. The last row of the table rules this out. If two different centers were shared, two angles in the common triangle would exceed $78\ang$. Its third angle would be less than $24\ang$. By the sine rule a side opposite one of the first two would have length at least $\sin(78\ang)/\sin(24\ang)>2.1$ since both first angles lie between $78\ang$ and $102\ang$. That side is a radius from the other center, impossible.

Finally suppose a shared outer radius is at least $1.45$. The two private rays lie on the same side of this radius, opposite the other shared ray. Both private radii are below $1.27$. Their angles to the long ray are in $(\arccos(-.13),\arccos(-.86))$, an interval shorter than $52\ang$. If both radii are below $1.13$, separation requires at least $2\arcsin(1/2.26)>52\ang$. If one is at least $1.13$, its angle lies in the narrower interval $(\arccos(-.29),\arccos(-.80))$, making the difference less than $46\ang$. Separation now requires at least $2\arcsin(1/2.54)>46\ang$. For either separation bound, maximize $(r^2+t^2-1)/(2rt)$ on the radius square by separate convexity and check its corners.
\end{proof}

\section{The minimax configuration}\label{sec:max}
For a unit private radius the angular optimum can be found by differentiation. A longer radius allows the private sites to be closer in angle. The following estimate controls that tradeoff.

\begin{aux}[Angular confinement]\label{lem:lens}
If $H(r,a,\p)\le A:=\co+\al$ in a low cell, then
\[
 1\le r<5/3,\qquad |\p|\le\arccos(r/2)-\pi/6 .
\]
Equality in the angular bound forces $r=1$ and $a=a_*$.
\end{aux}
\begin{proof}
At $r=5/3$ the tangent bound of Section~\ref{sec:rigidity} with $L=12/5$ is above $0.462$, whereas $A<0.461$. For $r=1$ and $\p=\pi/6$ we minimize $3-\sin a-2w\cos(a/2)$. Its derivative vanishes exactly at $2\sin^2(a/2)+w\sin(a/2)=1$, giving the asserted minimum. The bound at $5/3$ excludes all larger radii as well by radial monotonicity. By symmetry take $\p\ge0$. By monotonicity in $|\p|$ it suffices to prove strict inequality $H>A$ along the boundary $\p=\arccos(r/2)-\pi/6$ for $r>1$.

To treat the boundary choose two positive tangent parameters, affine in $r$, matching the two chord lengths at equality. Put
\[
 d_0=2\cos(a_*/2+\pi/12),\quad e_0=2\cos(a_*/2-\pi/12),\qquad
 d=d_0+\tfrac75(r-1),\quad e=e_0+\tfrac34(r-1).
\]
Apply $2D_+\le d+D_+^2/d$ and its analogue with $D_-,e$. Collecting sine and cosine gives
\[
 4de(H-A)\ge M-X\cos a-Y\sin a,
\quad\begin{aligned}
 M&=4de(2+r-A)-(d+e)(de+1+r^2),\\
 X&=2r(d+e)\cos\p,\\
 Y&=4de-2r(e-d)\sin\p .
 \end{aligned}
\]
At $r=1$ both tangencies are exact for $a=a_*$. Their derivatives in $a$ also agree there, so $M=X\cos a_*+Y\sin a_*$ and $X\sin a_*=Y\cos a_*$. Hence $M>0$ and $M^2-X^2-Y^2=0$ there.

Write $t=\tan((\pi/6-\p)/2)$, $h=1+t^2$. Then
\[
 hr=1-t^2+2\sqrt3t,\quad 2h\cos\p=\sqrt3(1-t^2)+2t,\quad
 2h\sin\p=1-t^2-2\sqrt3t .
\]
For each interval $[l,b]$ below substitute $t=(l+bz)/(1+z)$. For $z\ge0$ this covers the interval up to its right endpoint, reached in the limit. The coefficients $p_j$ of the polynomial
\[
 (1+z)^{12}h^6(M^2-X^2-Y^2)
\]
satisfy the following bounds. Each entry in column $j$ is a lower bound for $10p_j$. The initial zero is exact by tangency.
\begingroup\small
\setlength{\arraycolsep}{3.3pt}
\[
\begin{array}{c|rrrrrrr}
 [l,b]\ \backslash\ j &0&1&2&3&4&5&6\\\hline
 {[0,1/5]}&0&67&684&3066&7920&12973&13940\\
 {[1/5,27/100]}&11&171&1154&4733&13102&25720&36652
\end{array}
\qquad
\begin{array}{c|rrrrrr}
 &7&8&9&10&11&12\\\hline
  &9802&4364&1174&219&55&11\\
  &38163&28801&15361&5496&1184&116
\end{array}
\]
\endgroup
For reproducibility one may expand by ordinary multiplication with
\[
 \begin{array}{ll}
 1.732050807568<\sqrt3<1.732050807569,& .460829129084<A<.460829129085,\\
 1.404820379058<d_0<1.404820379059,&1.928382519330<e_0<1.928382519331 .
 \end{array}
\]
These enclosures follow by squaring and the half-angle formulas. More explicitly, set $T=l+bz$, $J=1+z$, and $D=J^2+T^2$. In the expressions for $M,X,Y$ multiply each of $r,d,e,\cos\p,\sin\p$ by $D$, using the displayed formulas for $t=T/J$, and homogenize each expression to degree three with $D$. This yields $D^3 M,D^3 X,D^3 Y$. Square by coefficient convolution and subtract. Ordinary interval operations with the four enclosures give the tabulated lower bounds. The intervals cover $0\le t\le2-\sqrt3$. The polynomial is positive for $t>0$, including the right endpoints by the leading coefficients. By continuity $M>0$, so Cauchy--Schwarz gives the desired strict inequality.
\end{proof}

\paragraph{Proof of \eqref{eq:max}.}
Suppose both excesses are at most $\al$. Apply Lemma~\ref{lem:center}, shrink the two shared outer radii to one and use Lemma~\ref{lem:lens} for each private site. The private sites have first coordinate at least $\sqrt3/2$. Both lie in both closed unit disks about $U_\pm=(\sqrt3/2,\pm1/2)$, since $r\le2\cos(|\p|+\pi/6)$ by the angular bound. In particular each second coordinate is between $-1/2$ and $1/2$. The site with smaller first coordinate can be moved horizontally left to the segment $U_-U_+$ without decreasing the distance to the other. The resulting distance is at most one by convexity of the disks. Equality requires the moved point to be an endpoint by strict convexity of squared distance on the segment, and requires no movement. The other point then attains the angular bound as well, by equality in its disk constraint. Thus the sites are exactly $U_+,U_-$, $a=a_*$, and strict hinge monotonicity forces the original two shared radii to be one.

\paragraph{Rigidity for the maximum on a family.} A family attaining the universal lower bound $\al$ for the maximum excess at unit separation and containing at least one edge consists of disjoint minimax pairs and isolated cells with excess at most $\al$, subject throughout to global separation. Indeed every edge must attain the pair bound. In a minimax cell the three angular gaps are $2a_*,\pi-a_*-\pi/6,\pi-a_*+\pi/6$, all distinct. Only the first can be the shared outer angle, and reflection fixes the partner uniquely.

\section{The minimum-sum configuration}\label{sec:sum}
Write $z=1-\cos\p$. First shrink the three radii to one, keeping the angular positions. At $r=1$ minimizing $H$ over $0\le a\le\pi/2$ gives the same equation as above with $w$ replaced by $v=\cos(\p/2)$. Allowing all $a$ only lowers the minimum. Since $H(1,a,\p)=3-\sin a-2v\cos(a/2)$ and $v=\sqrt{1-z/2}$, we can differentiate at the unique stationary point in $a$. With $u=\sin(a/2)$ the derivative of this minimum in $z$ is $\sqrt{1-u^2}/(2v)\ge\sqrt3/4$. Indeed $v=(1-2u^2)/u$ and $1/4\le u^2\le1/2$, giving $4u^2(1-u^2)\ge3(1-2u^2)^2$. Hence every low cell has
\[
 E\ge(\sqrt3/4)z,\qquad |\p|<36\ang,\qquad z<1/5 .
\]
For fixed $a$ we also have $H(1,a,\p)-H(1,a,0)=2\cos(a/2)(1-\cos(\p/2))\ge z/3$.
For arbitrary $r\ge1$ put $x=\cos a>0.1$ by the gap bound. The square of $\bar D=(D_++D_-)/2$ satisfies
\[
 \bar D^2=M_0-2rxz-\frac{r^2(1-x^2)z(2-z)}{\bar D^2},
 \qquad M_0=1+r^2+2rx .
\]
Since $\bar D^2\le M_0$, dividing $M_0-\bar D^2$ by $\sqrt{M_0}+\bar D$ at $r=2$ gives
\[
 H(2,a,\p)-H(2,a,0)\ge
 \left(\frac{2x}{\sqrt{5+4x}}+\frac{3.6(1-x^2)}{(5+4x)^{3/2}}\right)z\ge z/3 .
\]
For the last step $10.8+30x+13.2x^2>(5+4x)^{3/2}$ at $x=.1$, and the derivative of the left side exceeds that of the right throughout $[.1,1]$.

\paragraph{Proof of \eqref{eq:sum}.} For low neighbors with private radii $r,t$ and deviations $\p,\psi$ use their common $a$ and shrink the shared radii. If $r+t\ge3$, reduce to sum three. Decreasing both deviations to zero can only decrease the cost. At zero deviations the cost is strictly concave in each radius, so the sum is minimized at the endpoints $(1,2),(2,1)$. Minimizing $H(1,a,0)+H(2,a,0)$ in $\cos a$ gives the equation for $x_*$ and value $2\co+\be$. Equality forces zero deviations, unchanged radii and this unique angle.

If $r+t<3$, put $v=r+t-2$. Interpolate on $[1,2]$ at fixed deviations by concavity in each radius. In the radial interpolation the zero-deviation terms are
\[
 (1-v)\,2H(1,a,0)+v\big(H(1,a,0)+H(2,a,0)\big).
\]
Their lower bound is $2\co+v\be$. Both endpoint estimates contribute at least $z/3$ for each angle, so
\[
 E(Q)+E(R)\ge v\be+\tfrac13(2-\cos\p-\cos\psi).
\]
Separation gives $\cos(\p-\psi)\le(r^2+t^2-1)/(2rt)\le(1+v)/2$, since $rt\ge1+v$. Also $2-\cos\p-\cos\psi\ge(1-\cos(\p-\psi))/2$ by Cauchy--Schwarz. The sum is at least $v\be+(1-v)/12>\be$. This completes the pair proof.

\section{The overlap graph}\label{sec:family}
A fixed triple may be shared by more than two cells. To control these cliques, we need a better lower bound when neither private site has moved far from the unit circle. We call an outer radius long if it is at least $1.45$ and short otherwise.

\subsection{Radial and angular contributions}
We record sharper estimates for the graph argument. For a low cell with any one outer site chosen as the private site, of radius $r$, one has
\[
 E\ge m(r)+k(r)(1-\cos\p),
\]
where $m,k$ are linearly interpolated between the following columns.
\[
\begin{array}{c|rrrr}
 r&1&1.45&1.60&2.10\\\hline
 m&0&.0455&.056&.082\\
 k&.43&.48&.48&.48\\
 L&-&2.17&2.32&2.81
\end{array}
\]
Indeed concavity in $r$ reduces this to the four columns, with the first already proved. For each remaining column put $\rho=r/L$, $b=\sqrt{1+\rho^2}$, $x_0=\rho/b$. Apply $2\bar D\le L+\bar D^2/L$ with the identity above. Use
$b-\sin a-\rho x\ge b(x-x_0)^2/2$, obtained from the squared distance between unit vectors, and $z\le1/5$. In detail, $\bar D^2\le M_0$ and $2-z\ge9/5$ turn the identity into $\bar D^2\le M_0-2rxz-1.8r^2(1-x^2)z/M_0$, so that
\[
 H=2+r-\sin a-\bar D\ge2+r-\sin a-\frac L2-\frac{1+r^2}{2L}-\rho x+\rho xz+\frac{.9r^2(1-x^2)z}{L(1+r^2+2rx)} .
\]
Write $-\sin a-\rho x=-b+(b-\sin a-\rho x)\ge-b+b(x-x_0)^2/2$. Since $z\le1/5$, $b(x-x_0)^2/2\ge\frac52b(x-x_0)^2z$. Together these give
\[
 H\ge 2+r-L/2-(1+r^2)/(2L)-b
 +z\left[\tfrac52b(x-x_0)^2+\rho x+
 \frac{.9r^2(1-x^2)}{L(1+r^2+2rx)}\right].
\]
The constant exceeds $\co+m(r)$ by substitution. To check the bracket, subtract $.48$, multiply by $1+r^2+2rx$, and put $y=x-1/2$. For the resulting polynomial $\sum_{i=0}^3 f_i y^i$ the following rational bounds follow by expansion. The bounds on $b$ used in each row can be checked by squaring.
\[
\begin{array}{c|c|ccc}
 r & b\ \text{between} & f_0> & |f_1|< & f_2-|f_3|/2 >\\\hline
 1.45 & (1.202703,1.202704)& .03 & .75 & 9\\
 1.60 & (1.214752,1.214753)& .03 & .75 & 9\\
 2.10 & (1.248400,1.248401)& .03 & .75 & 9
\end{array}
\]
Thus the polynomial is bounded below by $.03-.75|y|+9y^2>0$ on $|y|\le1/2$.

\paragraph{Two short private radii.} Suppose $1\le r,t\le1.45$. Put $v=(r+t-2)/.45$, $K=k(r)+k(t)=.86+.05v$. The sum of their excesses is at least
\[
 .0455v+K-\sqrt{K^2-2k(r)k(t)(1-q)},\quad q=\cos(\p-\psi),
\]
by projecting the weighted sum of the two unit directions. Here $k(r)k(t)\ge.43(.43+.05v)$. For $v\le1$, $q\le.5+.225v$ as before. For $v\ge1$ the smallest allowed product $rt$ at fixed sum occurs at $r=1.45$, $t=1+.45(v-1)$ or conversely. The resulting cosine bound is convex in $t$, so its endpoint chord gives $q\le.725+.04(v-1)$. In either case the excess sum exceeds $.110$. Indeed, with $d=.110-.0455v$, a lower bound for $2k(r)k(t)(1-q)-2Kd+d^2$ is
\[
 \begin{cases}
 .0078-.004455v-.00305475v^2,&0\le v\le1,\\
 -.060613+.056003v+.00490025v^2,&1\le v\le2 .
 \end{cases}
\]
Both minima occur at $v=1$ and equal $.00029025$. Since $K-d>0$, the squared comparison proves the strict bound.

\subsection{Cliques with a fixed shared triple}
Suppose $n$ low cells share their center and the same two outer sites. Their private angles all lie in $(-36\ang,36\ang)$ about the same axis. At most two radii are at most $1.6$, since the cosine of the angle between two such rays is at most $\max\{.8,1-1/(2\cdot1.6^2)\}<\cos36\ang$. At most two exceed $1.6$, since their deviations have absolute value below $20\ang$ by the table, and their pairwise angles exceed $25\ang$ by the cosine law on $[1.6,2.1]^2$. These cosine bounds follow by separate convexity.

For any subfamily of $j$ such cells with radii $r_i$, their excess sum is at least
\[
 B_j=\sum_i m(r_i)+\frac{.43}{j}\sum_{i<h}\left(1-\frac{r_i^2+r_h^2-1}{2r_ir_h}\right).
\]
Indeed for unit directions $u_i$ and the axis unit vector $e$, $j\sum|u_i-e|^2\ge\sum_{i<h}|u_i-u_h|^2$. The function $m$ is concave and the cosine quotient separately convex. Thus minima on radius boxes occur at corners. The following lower bounds follow by endpoint substitution.
\[
\begin{array}{c|c|c}
 j&\text{box}& B_j\text{ at least}\\\hline
 2 &[1,1.6]^2&.099\\
 2 &[1.6,2.1]^2&.153\\
 3 &[1,2.1]\times[1.45,2.1]\times[1.6,2.1]&.1659
\end{array}
\]
For $n=4$ the first two rows give $.252>3\be$. For $n=3$ the largest radius exceeds $1.6$. If the two others are short, the sum exceeds $.110+.056>2\be$. Otherwise the last row gives at least $.1659>2\be$. For $n=2$ use the sharp pair theorem. Thus the clique has total excess at least $(n-1)\be$, strictly for $n\ge3$.

\subsection{Proof of the family bound and its equality cases}
Remove any vertex with $E>\be$. This decreases $\tau$ by at most one, leaving strict slack. In the remaining graph, take a cell with an outer radius at least $1.45$. By Lemma~\ref{lem:center} every neighbor must replace that site. The vertex and all its neighbors form exactly a clique of the kind just treated. Removing this clique of size $n$ decreases $\tau$ by at most $n-1$, since all its neighbors can be included in a cover of the original graph along with a cover of the remainder. For $n=1$ its excess is positive. Otherwise the clique estimate bounds the removed excess below by $\be$ times the decrease in $\tau$.

After repeating, all remaining radii are short. On each connected component the center is common by Lemma~\ref{lem:center}. Assign each cell the sum of the polar angles of its outer sites modulo $360\ang$. Adjacent sums have circular distance strictly between $40\ang$ and $72\ang$. The upper bound follows from the private deviations. For the lower bound the cosine is at most $\max\{.725,1-1/(2\cdot1.45^2)\}<\cos40\ang$. Divide the circle into nine consecutive half-open arcs of $40\ang$, cycling through three colors. This is a proper coloring.

The remaining step is the standard $4/3$ vertex-cover rounding bound for three-colorable graphs, also a consequence of Singh's characterization \cite{singh}. We include the argument. Set $x_Q=E(Q)/.110$. Every edge has endpoint sum at least one. Choose $u$ uniformly in $[0,1/2]$ and one of the three colors uniformly. Take all vertices with $x_Q<u$ and all of that color with $u\le x_Q<1-u$. The selected set is independent by the edge inequality. The probability of being in its complementary cover is $4x_Q/3$ for $x_Q\le1/2$, and $1-2(1-x_Q)/3\le4x_Q/3$ for $1/2\le x_Q\le1$. Thus the remaining sum is at least $.110(3/4)\tau>\be\tau$ whenever an edge remains. Summing all removal bounds proves the result.

For equality, the remaining vertices must be isolated with zero excess, and every removal must be a sum-optimal pair. Each pair contains one long vertex and one short vertex. All short vertices in the partition have excess below $.003$ and are independent by the pair inequality. Any additional neighbor of a long vertex must share the same triple as its partner. A short neighbor would then be adjacent to that partner. A long neighbor must also replace its own long radius by Lemma~\ref{lem:center}, so its short partner would be adjacent to the first short partner. Both are impossible. The converse follows by addition, and a single optimal pair proves sharpness. Rescaling restores $s$. \hfill$\square$

\paragraph{A chain of cells.}
For a list of $N+3$ distinct separated sites take the $N$ consecutive four-site windows. The overlap graph is a path. Disjoint consecutive pairs require at least $\lfloor N/2\rfloor$ vertices in a cover, and taking alternate vertices realizes this number. Hence the excess sum is at least $\be s\lfloor N/2\rfloor$, strictly for $N\ge3$ by the equality classification. This is a universal bound in terms of $\tau$. A prescribed path may have a larger optimum.

\section{Curvature from the local minimum}\label{sec:local}
Let $M$ be a smooth complete simply connected Riemannian surface with Gaussian curvature $K\le0$. Use the intrinsic geodesic hull in \eqref{eq:F}. At $o\in M$ put
\[
 f_o(s)=\inf\{F(Q):Q\subset\overline B(o,s),\ |Q|=4,\ d(i,j)\ge s\text{ for distinct }i,j\in Q\}.
\]
All four sites are free. No site is prescribed to be $o$.

\begin{theorem}[Local curvature]\label{thm:local}
As $s\downarrow0$ one has
\[
 f_o(s)=\co s+\frac{\sqrt3}{16}K(o)s^3+O(s^4).
\]
\end{theorem}
\begin{proof}
Let $-a^2,-b^2$ be the minimum and maximum curvature on $\overline B(o,3s)$, with $a\ge b\ge0$. We prove $A_a(s)\le f_o(s)\le A_b(s)$.

On a Hadamard surface polar coordinates about any point are global off the pole, and metric balls are convex \cite{petersen}. A complete geodesic divides the plane into two convex sides, since two distinct geodesics cannot meet twice. Thus a triangle is the intersection of its three inward half-planes. For four sites, if no site belongs to the closed triangle of the others, they form a geodesic quadrilateral with intersecting diagonals. One way to see the dichotomy is to take the outer boundary of the union of the four closed triangles. An edge with the two other sites on the same side is supporting. If the other sites are on opposite sides it is interior except at its endpoints. With no site in the triangle of the others, every site is extreme, the supporting edges form the boundary cycle, and the opposite pairs alternate on this cycle. Degenerate triples give the first case directly.

\emph{Step 1. Polar comparison.} Fix $P\in\overline B(o,s)$. The polar metric at $P$ is $\dd r^2+J(r,\theta)^2\dd\theta^2$, where $J''+KJ=0$, $J(0)=0$, $J'(0)=1$, and $J>0$ for $r>0$ since there are no conjugate points. The $2s$-ball at $P$ lies in the $3s$-ball at $o$, so $-a^2\le K\le-b^2$ along every radial geodesic of length at most $2s$. Put $S_c(r)=\sinh(cr)/c$ with $S_0(r)=r$. Then, for $0<r\le2s$,
\[
 S_b(r)\le J(r,\theta)\le S_a(r).
\]
Indeed the Wronskian $\omega=J'S_a-JS_a'$ satisfies $\omega(0)=0$ and $\omega'=(-K-a^2)JS_a\le0$. Hence $\omega\le0$ and $(J/S_a)'=\omega/S_a^2\le0$. Since $J/S_a\to1$ as $r\downarrow0$, this gives $J\le S_a$. The same computation with $b$ gives $(J'S_b-JS_b')'=(-K-b^2)JS_b\ge0$ and hence $J\ge S_b$.

\emph{Step 2. Hinge comparison.} Let $X,Y$ have polar coordinates $(r_1,\theta_1),(r_2,\theta_2)$ at $P$ with $0<r_i\le2s$, and let $\theta\in[0,\pi]$ be the angle $XPY$. Write $d_c$ for the opposite side in $M_c$, as in Theorem~\ref{thm:single}. We claim
\[
 d_b(r_1,r_2,\theta)\le d(X,Y)\le d_a(r_1,r_2,\theta),
 \quad\text{hence}\quad
 g_a(r_1,r_2,\theta)\le\half(r_1+r_2-d(X,Y))\le g_b(r_1,r_2,\theta).
\]
For the upper bound, write the geodesic from $\tilde X$ to $\tilde Y$ in $M_a$ in polar coordinates $(\rho(t),\phi(t))$ about the image of $P$. By convexity of model balls, $\rho\le\max(r_1,r_2)\le2s$. If $\theta=\pi$ the bound is the triangle inequality. Otherwise the model geodesic avoids the pole, and the curve in $M$ with the same polar coordinates joins $X$ to $Y$. Its length is
\[
 \int\sqrt{\rho'^2+J(\rho,\phi)^2\phi'^2}\,\dd t
 \le\int\sqrt{\rho'^2+S_a(\rho)^2\phi'^2}\,\dd t=d_a(r_1,r_2,\theta).
\]
For the lower bound, take the minimizing geodesic from $X$ to $Y$ in $M$. It stays in $\overline B(P,\max(r_1,r_2))$ by convexity. If it passes through $P$, then $d(X,Y)=r_1+r_2\ge d_b(r_1,r_2,\theta)$. Otherwise transplant its polar coordinates to $M_b$. The transplanted curve joins the points with polar coordinates $(r_1,\theta_1)$ and $(r_2,\theta_2)$, whose model distance is $d_b(r_1,r_2,\theta)$ whatever the winding of the curve. Its length is at most $d(X,Y)$ by $S_b\le J$.

\emph{Step 3. The lower bound $f_o(s)\ge A_a(s)$.} Let $Q\subset\overline B(o,s)$ be $s$-separated. Every pair distance is at most $2s$. If a site $P$ lies in the closed geodesic triangle of the other three, order these cyclically about $P$ with radii $r_i\in[s,2s]$ and gaps $\theta_i$. Each gap is at most $\pi$, since otherwise the three outer sites lie in an open convex side of a geodesic through $P$, and so does their triangle. The geodesic hull is the triangle, so the outer distances sum to $2W(Q)$. As in \eqref{eq:cyclic}, Step~2, the monotonicity of $g_a$ in the radii and the angle convexity of Lemma~\ref{lem:hinge} in $M_a$ give
\[
 F=\sum_i\half\big(r_i+r_{i+1}-d(X_i,X_{i+1})\big)
 \ge\sum_i g_a(r_i,r_{i+1},\theta_i)\ge\sum_i h_a(s,\theta_i)\ge A_a(s).
\]
Otherwise $Q$ is a geodesic quadrilateral with intersecting diagonals. Let $P$ be the intersection point, which lies in $\overline B(o,s)$ by convexity. The gaps at $P$ alternate between $\theta$ and $\pi-\theta$, and the diagonal sum equals the sum of the four radii, each at most $2s$. Hence $F$ is again the sum of the four hinge terms, and Step~2 bounds each below by its value in $M_a$. Let $\rho$ be the smallest radius. Every other site $Y$ satisfies $s\le d(X,Y)\le\rho+d(P,Y)$, where $X$ is the site of radius $\rho$, so its radius is at least $\max(\rho,s-\rho)$. This uses only the triangle inequality in $M$. The chain of inequalities in the proof of Theorem~\ref{thm:single} now gives $F\ge B_a(s)>A_a(s)$. The model points need not be separated, since only these radius bounds are used.

\emph{Step 4. The upper bound $f_o(s)\le A_b(s)$.} Take $o$ and the three points at distance $s$ from $o$ on rays $120\ang$ apart. Each pair of them lies in a closed sector at $o$ of angle $2\pi/3<\pi$. Such a sector is the intersection of two convex sides, so it contains the chord. The three chords therefore wind once about $o$, and the closed triangle contains $o$. By Step~2 each chord is at least $d_b(s,s,2\pi/3)\ge\sqrt3s$, since $\arsinh(c\sinh u)\ge cu$ for $0\le c\le1$. Thus the set is $s$-separated, lies in $\overline B(o,s)$ and has a site in the triangle of the others. By the cyclic identity and Step~2, $F\le3g_b(s,s,2\pi/3)=A_b(s)$.

\emph{Step 5. The expansion.} From $\sinh u=u+u^3/6+O(u^5)$ and $\arsinh y=y-y^3/6+O(y^5)$,
\[
 \arsinh(c\sinh u)=cu+\tfrac16c(1-c^2)u^3+O(u^5).
\]
With $c=\sqrt3/2$ and $u=\kappa s$ we get $b_\kappa(s,2\pi/3)=\tfrac{\sqrt3}2s+\tfrac{\sqrt3}{48}\kappa^2s^3+O(\kappa^4s^5)$, hence
\[
 A_\kappa(s)=3\big(s-b_\kappa(s,2\pi/3)\big)=\co s-\frac{\sqrt3}{16}\kappa^2s^3+O(s^5)
\]
uniformly for bounded $\kappa$. Since $K$ is $C^1$, its extreme values on $\overline B(o,3s)$ satisfy $-a^2=K(o)+O(s)$ and $-b^2=K(o)+O(s)$. Substituting into $A_a(s)\le f_o(s)\le A_b(s)$ gives $f_o(s)=\co s+\frac{\sqrt3}{16}K(o)s^3+O(s^4)$.
\end{proof}

The three-point extent of a ball is the supremum of the mean of the three pair distances. Veronelli \cite[Theorem 1 and Section 1]{veronelli} recovers scalar curvature from local extent and discusses the boundary variant. For three points on the radius-$s$ circle enclosing $o$ and a fourth fixed at $o$, $F$ equals $3s$ minus three halves of that mean. The cubic term is therefore closely related to the extent expansion, with scalar curvature twice Gaussian curvature. The additional comparison here is the lower bound over four free sites, including strictly convex quadrilaterals.

\section{An arithmetic realization at one prime}\label{sec:prime}
Fix a prime $p$. For an integral tensor $T$ with nonzero reduction set
\[
 L_p(T)=C_{\mathbb Q}(T)-C_{\mathbb F_p}(T\bmod p).
\]
The subscript on $C$ specifies the field over which flattening ranks are computed. Both integrals use the same placement and line measure. For a primitive integral array in fixed bases define its projective Euclidean height by $\log\|T\|_2$ with the natural logarithm. This one-prime comparison has no $\log p$ weight. For the broader arithmetic setting see \cite{arith,feng}.

\begin{proposition}[Equal heights]\label{prop:prime}
For every prime $p$ there exist primitive four-site arrays $U_p,V_p$ of local dimension eight and equal height, with identical rational singleton ranks and nonzero simple reductions at $p$, such that
\[
 L_p(U_p)-L_p(V_p)=F(Q)
\]
for every placement of the four sites. Products of these arrays over a family realize the sum of the $F(Q)$ with equal heights on the two sides.
\end{proposition}
\begin{proof}
A weighted binary label with weights $(a,b)$ has coefficients $a,b$ on the all-zero and all-one strings and zero elsewhere. In $U_Q$ give three wires weights $(1,p)$ and the remaining three weights $(1,2p)$. In $V_Q$ give each common bit weights $(1-2p^2,3p)$. These weights are coprime in each factor. Indeed $1-2p^2$ is prime to $p$ and nonzero modulo three, since squares modulo three are zero or one. Products of primitive arrays remain primitive by reduction at each prime. The identity
\[
 (1-2p^2)^2+(3p)^2=(1+p^2)(1+4p^2)
\]
shows that both squared norms are $((1+p^2)(1+4p^2))^3$.

Over $\mathbb Q$ all weights are nonzero and can be removed by an invertible diagonal map on one leg per factor. Both singleton ranks are eight. Modulo $p$ only the all-zero term survives, with coefficient one. Its cost is zero. Thus the difference of losses is the original cost difference. Overlapping products use independent factors grouped at each site. Norms and flattening ranks multiply and regrouping only permutes coordinates. The same identities therefore hold on the entire family.
\end{proof}

For example, $p=2$ gives weights $(1,2),(1,4)$ and $(-7,6)$, with common squared norm $85^3$. In the Euclidean plane Theorem~\ref{thm:overlap} gives a lower bound $N\co s+\be s\tau$ on the difference of the two product losses. The equality configurations are unchanged. The same conclusion holds for compatible Euclidean spectral prices under \cite{oai}, since only common labels, changes of basis and simple tensors occur. This example controls one chosen reduction and does not assert a global height formula.

\section{Scope of the spectral interpretation}\label{sec:spectral}

\subsection{Products and direct sums}
A spectral point $f$ on tensors is normalized on the unit, multiplicative on products, additive on sitewise block sums and monotone under local linear maps \cite{strassen}. A compatible logarithmic price is a scaled logarithm of such a point on each finite site set, unchanged by padding with unused sites. On a finite set $Q$ of positive diameter in the Euclidean plane, we use the spectral price
\[
 \mathcal H_Q(T)=W(Q)\log_2 f_Q(T)
\]
of \cite[Theorem~1.1]{oai}. In particular $\mathcal H_Q$ agrees with the integrated log rank $C$ on products of shared labels. A sitewise block sum $S\oplus T$ puts the two tensors in separate diagonal blocks, replacing each local space by the direct sum of the two corresponding spaces. On every nontrivial cut the flattening ranks add.

\paragraph{Three sites.}
Place sites $1,3,2$ at $(-1,0),(0,0),(1,0)$, respectively. The cuts isolating sites $1$ and $2$ each have mass one, and the remaining cut has mass zero. The wires $13$ and $23$ have rank profiles $(2,1)$ and $(1,2)$ on the two positive-mass cuts. Their block sum has profile $(3,3)$, so its integrated log rank is $2\log_2 3$. Since $W=2$ and each wire costs one, both spectral values equal $\sqrt2$. Additivity gives the spectral price $2\log_2(2\sqrt2)=3$ for the sum.

\paragraph{Four sites.}
Heddon \cite{heddon} studies the direct-sum defect on the unit square. For the two tensors of Section~\ref{sec:cuts} we can express the defect at any placement in terms of $F(Q)$ and $W(Q)$ alone.

\begin{proposition}[Direct-sum defect for a cell]\label{prop:directsum}
Let $Q$ consist of four distinct sites in the Euclidean plane. Put $W=W(Q)$, $t=F(Q)/W$ and $h(x)=\log_2(1+2^x)$. Then $0<t<1$ and
\[
 C(U_Q\oplus V_Q)-\mathcal H_Q(U_Q\oplus V_Q)
   =W\big((1-t)h(0)+t h(1)-h(t)\big)>0.
\]
\end{proposition}
\begin{proof}
The mass of balanced cuts is $F(Q)$ by Lemma~\ref{lem:split}. It is positive by Theorem~\ref{thm:single} applied with the minimum pair distance. A vertex of the convex hull lies outside the convex hull of the other three sites. An open set of lines therefore isolates that vertex, even when the four sites are collinear. The singleton mass $W-F(Q)$ is positive as well.

On singleton cuts the block sum has rank $8+8=16$, and on balanced cuts it has rank $16+8=24$. Hence
\[
 \begin{aligned}
 C(U_Q\oplus V_Q)
   &=W\big((1-t)\log_2 16+t\log_2 24\big)\\
   &=3W+W\big((1-t)h(0)+t h(1)\big).
 \end{aligned}
\]
The individual spectral prices are $3W+F(Q)$ and $3W$. Thus $f_Q(U_Q)=2^{3+t}$ and $f_Q(V_Q)=2^3$. By spectral additivity,
\[
 \mathcal H_Q(U_Q\oplus V_Q)
  =W\log_2(2^{3+t}+2^3)=3W+Wh(t).
\]
Subtracting gives the formula. Since $h''(x)=(\ln 2)2^x/(1+2^x)^2>0$ and $0<t<1$, the difference is strictly positive.
\end{proof}

For the unit square, $W=2$ and $F(Q)=2\sqrt2-2$. The integrated log rank of the block sum is approximately $8.484599$, while its spectral price is approximately $8.443843$. The one-cell and overlap estimates compare $U_Q$ and $V_Q$ separately and therefore apply to both cost rules.

\subsection{Shared labels in a model plane}

Suppose a compatible spectral system on an entire model plane realizes the prescribed wire distances. Let $\delta(I)$ denote its cost for one bit shared by $I$. Use the copying and convexity results of \cite[Corollary 3.4, Proposition 5.2 and Section 5.1]{oai}. For $Q=\{A,B,C,D\}$ the intersecting submodularity slack is
\[
 \Psi_{AC\mid BD}=\delta(ABC)+\delta(ACD)-AC-\delta(Q)\ge0 .
\]
Put $e(I)=W(I)-\delta(I)$ for a triple. Copying gives $e(I)\ge0$ and
\[
 \tfrac12(AB+BC+CD+DA)-\delta(Q)
   =\Psi_{AC\mid BD}+e(ABC)+e(ACD).
\]
The three tour excesses sum to the six wire costs less $3\delta(Q)$. Either diagonal of a tour may serve as the common pair in the submodularity inequality. The tour excess agrees with the corresponding slack for every tour and both choices of diagonal exactly when $\delta(I)=W(I)$ for all four triples.

For completeness, $\delta(Q)\le W(Q)$ in either model under those same hypotheses. Start with a doubled edge. When inserting a vertex $z$ between sites $x,y$ in a boundary tour, the increment of a shared bit is at most $(xz+zy-xy)/2$ by copying. Insert all extreme vertices in cyclic order. These increments telescope to half the hull perimeter. Adding another leg at an existing site leaves the price unchanged. Convexity of the price in the position of that leg extends the upper bound to the geodesic hull, and discarding the leg supplies the reverse comparison with the price before insertion.

Consequently the six wire costs less $3\delta(Q)$ are bounded below by $F(Q)$. In the Euclidean plane the shared-label formula in \cite{oai} gives $\mathcal H_Q(U_Q)-\mathcal H_Q(V_Q)=F(Q)$. In the hyperbolic plane our result is a theorem about intrinsic half-perimeter. The argument supplies neither a full spectral extension there nor attainment for hypothetical spectral prices with smaller shared-label costs.

\subsection{A different constraint on the wires}
If one asks instead for all six distances to approximate one, the least Euclidean maximum absolute error is $3-2\sqrt2$. For minimum and maximum distances $m,D$, any convex quadrilateral has an angle at least $90\ang$, so $D\ge\sqrt2m$. With a site in the closed triangle of the others one gap is at least $120\ang$, yielding $D\ge\sqrt3m$. Thus $1+\epsilon\ge\sqrt2(1-\epsilon)$, with equality for a square of side $2/(1+\sqrt2)$. The square optimizes that distance-fitting problem.

\section{Consequences and an open problem}
For one cell, the cut representation and nonnegativity have established antecedents. Theorem~\ref{thm:single} gives a separation-dependent remainder and distinguishes the hull types. The main distinction for two cells is that the angular displacement needed to equalize excesses differs from the radial displacement that minimizes the sum. For families, the argument uses the geometry twice. It forces large-radius neighborhoods to be cliques with a definite total cost, and it gives the remaining graph a three-coloring with a stronger edge bound. The rounding factor itself is standard \cite{singh}. The sharp universal coefficient follows from the two structural steps and the single optimal edge. Proposition~\ref{prop:directsum} gives another interpretation of $F(Q)/W(Q)$ as the weight of the balanced cuts in the direct-sum calculation.

One further problem is to fix the overlap graph in advance. Already for a path on three cells, equality in the universal estimate is impossible. Determining the infimum for longer paths, or its growth per cell, requires information beyond the vertex-cover number.

\paragraph{Verification.}
Decimal bounds in the proofs are rational unless marked as approximations or truncated by ellipses. All finite inequalities are specified above. For the elementary trigonometric comparisons one can use $3.14159265358979<\pi<3.14159265358980$ and the Taylor polynomial for cosine through degree 26 with remainder bounded by $|x|^{28}/28!$. Separate calculations checked the coefficient bounds with rational intervals and the seven cut ranks of both arrays over $\mathbb Q$ and modulo each of $2,3,5,7,13,53$. For Proposition~\ref{prop:directsum} we checked all seven flattenings of the block sum over $\mathbb Q$ and evaluated the defect on the unit square, on a collinear set and on further sample configurations. The proofs do not rely on numerical sampling.

\paragraph{AI disclosure.}
Esther Notik posed the question of geometric frustration for planar tensor prices and requested sharp bounds and equality cases. Codex (OpenAI, Astra 6.3) developed the arguments, drafted the manuscript, prepared the figures and ran computational checks. It later revised the spectral interpretation and added Proposition~\ref{prop:directsum}. Claude (Anthropic, Opus 5.5) checked the proofs line by line, recomputed the certificates independently, checked Proposition~\ref{prop:directsum}, added citations and revised the exposition, including the proof of Theorem~\ref{thm:local}.

\end{document}